\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[hmargin=1in,vmargin=0.83in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,xcolor}
\definecolor{ink}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfstartview=FitH,pdfcreator={},pdfproducer={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}]{hyperref}
\pdftrailerid{}
\def\sourceonly{1}
\def\proofzip{Two Errors in Einstein's 1917 Quantization Argument.zip}
\IfFileExists{\proofzip}{%
\immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\proofzip} >>} file {\proofzip}%
\edef\proofstream{\the\pdflastobj}%
\immediate\pdfobj{<< /Type /Filespec /F (\proofzip) /UF (\proofzip) /EF << /F \proofstream\space 0 R >> >>}%
\edef\proofspec{\the\pdflastobj}%
\pdfnames{ /EmbeddedFiles << /Names [(\proofzip) \proofspec\space 0 R] >> }%
}{%
\ifdefined\sourceonly
  \PackageWarningNoLine{paper}{Source-only build requested. No archive embedded}%
\else
  \PackageError{paper}{Missing companion ZIP}{Place the matching ZIP beside paper.tex or use the source-only build in README.md.}%
\fi}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\iota}
\newcommand{\Lie}{\mathcal L}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\allowdisplaybreaks[2]
\title[Einstein's 1917 quantization argument]{Two Errors in Einstein's 1917 Quantization Argument}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{30 December 2026. \quad\href{https://doi.org/10.5281/zenodo.25810671}{doi:10.5281/zenodo.25810671}}
\subjclass[2020]{Primary 37J39, 70H20. Secondary 37D40, 53D10, 01A60}
\keywords{Einstein, old quantum theory, Hamilton--Jacobi equation, invariant graph, horocycle flow, first integrals}
\begin{document}
\begin{abstract}
In 1917 Einstein claimed that a momentum field obtained from one motion necessarily has a potential. He also claimed that solving for the momenta from as many algebraic first integrals as degrees of freedom always gives a complete differential. We disprove both assertions in one positive definite geodesic system on a closed four-manifold. Four polynomial integrals define a regular level on which every trajectory is dense. Neither local momentum branch admits a potential. A second example tests the first claim with a single global analytic branch. Every trajectory is dense on its graph, yet the momentum form is nowhere closed. Three integrals determine this graph on a singular real level, fewer than the four required by the second claim. In this constant-coefficient family no positive definite metric admits four independent global smooth first integrals algebraic or analytic in momentum. The examples attain the minimum dimensions for nonclosed invariant graphs, three for one dense orbit and four for density of every orbit. Quantization on Lagrangian tori is unaffected.
\end{abstract}
\maketitle

\section{The two implications}
Einstein wanted the action around a loop to remain unchanged under continuous deformation of the loop. In the addendum to his 1917 paper he argued that the necessary differential condition followed from the motion itself. He stated the first implication as a theorem \cite[p.~91]{E}.
\begin{quote}
\emph{Liefert eine Bewegung ein $p_i$-Feld, so besitzt dieses notwendig ein Potential $J^*$.}\par
\smallskip\noindent If a motion yields a $p_i$-field, then this field necessarily has a potential $J^*$.
\end{quote}
On p.~92 Einstein supposes that $n$ first integrals $R_k(q,p)=c_k$ are algebraic in the momenta, where $n$ is the number of degrees of freedom. He concludes, referring to his equation (14),
\begin{quote}
\emph{\ldots\ so ist $\sum p_i\,\dd q$ immer ein vollst\"andiges Differential, wenn man die $p_i$ verm\"oge 14) durch die $q_i$ ausgedr\"uckt denkt.}\par
\smallskip\noindent \ldots\ then $\sum p_i\,\dd q$ is always a complete differential when one uses (14) to express the $p_i$ in terms of the $q_i$.
\end{quote}
Both English translations are our own. We retain the printed $\dd q$ in the quotation and read it as $\dd q_i$ in the sum, as in Einstein's equations (9) and (10). We use $n$ for his $l$.

Both claims have a local test. Even a multivalued potential requires the momentum form $\alpha$ to satisfy $\dd\alpha=0$ on each regular branch. Failure at a point gives arbitrarily small loops with nonzero action.

\smallskip\noindent\textbf{What a single motion determines.}
Einstein allows finitely many limiting momenta at each configuration and understands return as arbitrarily close approach (pp.~87--89). His letter to Ehrenfest of 3 June 1917 confirms this reading \cite[p.~13]{Af}, \cite[\S8.5]{Gi}. We therefore take the momentum values to be the fibre of the orbit closure. In Theorem~\ref{positive} every forward tail recovers both branches.

\newpage
\begin{theorem}[A simultaneous positive definite counterexample]\label{positive}
There is a real analytic Riemannian metric on a closed connected four-manifold with four global polynomial first integrals of degrees $1,2,2,2$ having a compact connected regular common level $\Lambda$ at positive energy. Every orbit in $\Lambda$ is dense there. The projection of $\Lambda$ has two sheets over a full-dimensional open band and one point per fibre at the two folds. The four integrals have invertible momentum derivative on each open sheet. Neither sheet admits a momentum potential on any nonempty open subset.
\end{theorem}

The proof in \S\ref{sec:positive} couples a horocycle flow to a spherical degree of freedom. A stronger demand is a single smooth momentum over every configuration. On an invariant graph, a dense orbit determines just such a field.

\begin{theorem}[Sharp dimensions]\label{main}
Let $Q$ range over closed connected manifolds of positive dimension and $g$ over smooth Riemannian metrics on $Q$. For smooth invariant graphs of $H_g(q,p)=\tfrac12g_q^{-1}(p,p)$ with $\dd\alpha\not\equiv0$, the minimum dimension of $Q$ is
\[
\begin{array}{lc}
\text{some graph orbit dense in the graph}&3,\\
\text{every graph orbit dense in the graph}&4.
\end{array}
\]
Both bounds are attained with real analytic data and $\dd\alpha$ nowhere zero. The second lower bound holds more generally if the projected velocity $X$ satisfies $\alpha(X)>0$ everywhere.
\end{theorem}

\begin{theorem}[A single sheet with full integral rank]\label{joint}
There is a closed three-manifold with a regular indefinite quadratic Hamiltonian and three global fibre-linear first integrals forming a coordinate system on every cotangent fibre. On one common level every orbit is dense in the level, but the exterior derivative of the momentum form never vanishes. This level is null. In dimension four the same conclusions hold at positive energy with $\alpha(X)=1$.
\end{theorem}

All examples are autonomous, as on Einstein's pp.~83 and 85. For positive metrics Theorems~\ref{sheet} and~\ref{obstruction} separate unique real solvability from full integral rank in our four-dimensional family.

\section{The oscillator and the missing condition}\label{sec:osc}
Use Cartesian positions $(x,y,z)$ and momenta $(p,q,s)$, with
\[
 H=\tfrac12(x^2+y^2+z^2+p^2+q^2+s^2),\quad
 E=\tfrac12(x^2+p^2),\quad L=xq-yp .
\]
Hamilton's equations give $\dot E=\dot L=0$, whereas $\{E,L\}=-xy-pq$.
At $(1,0,0;1,1,1)$, the fibre derivative of $(H,E,L)$ and the bracket are
\[
 P=\begin{pmatrix}1&1&1\\1&0&0\\0&1&0\end{pmatrix},
 \qquad \det P=1,\qquad \{E,L\}=-1.
\]
On the local branch $(H,E,L)=(2,1,1)$ one can see the failure directly:
\[
 p=\sqrt{2-x^2},\quad q=(1+yp)/x,\quad
 s=\sqrt{4-x^2-y^2-z^2-p^2-q^2}.
\]
On $|x-1|,|y|,|z|<1/100$ we have $0<p<2$ and $0<q<11/10$, so $s^2=2-y^2-z^2-q^2>0$. The level equations determine this branch uniquely for $p,s>0$. At the centre $\partial_x q=-1$ and $\partial_y p=0$.

There is even a test using only first derivatives. If $J$ were a potential on a smaller box, set $z=0$. Since $p$ is independent of $y$, the difference $J(x,y,0)-J(x,0,0)$ has zero $x$-derivative and is independent of $x$. Its $y$-derivative at zero would then also be independent of $x$, whereas $q(x,0)=1/x$. This disproves the implication after (14) taken on its own. The oscillator is periodic. Theorem~\ref{positive} addresses the additional demand for density.

\begin{proposition}\label{criterion}
Suppose $F(q,p(q))=c$ on an open set, where $P=F_p$ is square and invertible. Put $Q_0=F_q$ and $B=Dp$. The momentum form is closed there exactly when all pairwise Poisson brackets vanish on this branch.
\end{proposition}
\begin{proof}
The chain rule gives $Q_0+PB=0$. Thus
\begin{equation}\label{bracket}
 (\{F_i,F_j\})=Q_0P^{\mathsf T}-P Q_0^{\mathsf T}
             =P(B^{\mathsf T}-B)P^{\mathsf T}.
\end{equation}
Invertibility proves the assertion. Only bracket values on the branch enter.
\end{proof}
In particular, conservation $\{F_i,H\}=0$ cannot replace mutual commutation. Neither algebraicity nor the topology of a common level enters the argument.

\section{What Hamilton's equations imply}
Write $\theta=p_i\,\dd q^i$, $\omega=-\dd\theta$ and $\ii_{X_H}\omega=\dd H$. For the section $j(q)=(q,\alpha_q)$ put $h=H\circ j$ and $X=H_p\circ j$. Then
\begin{equation}\label{graph}
 j(Q)\text{ is invariant}\quad\Longleftrightarrow\quad
 \ii_X\dd\alpha=-\dd h .
\end{equation}
Indeed, writing $B_{ij}=\partial_j\alpha_i$, tangency is $BX=-H_q$, precisely Einstein's equation (12) on p.~86. The two sides of \eqref{graph} are $(B-B^{\mathsf T})X$ and $-H_q-B^{\mathsf T}X$. Compactness gives completeness of the restricted flow. A dense orbit makes $h$ constant by conservation and continuity. Thus
\begin{equation}\label{kernel}
 \ii_X\dd\alpha=0,\qquad \Lie_X\dd\alpha=0,
\end{equation}
the second equality by Cartan's formula. One obtains a kernel vector for the skew part of the derivative. Einstein needs the entire skew part to vanish.

His continuation argument on pp.~91--92 follows a local Hamilton--Jacobi solution along one characteristic and its neighborhood. Matching limiting momenta on the characteristic does not identify the continued gradient fields on a common open neighborhood. If one fixed gradient agreed with the motion at a dense set in that neighborhood, continuity would indeed suffice. The examples below preclude precisely this extra conclusion.

\begin{proof}[Lower bounds in Theorem~\ref{main}]
For $H_g$, $\alpha(X)=2h$ is a positive constant since the zero section is stationary. In dimension one all two-forms vanish. In dimension two a nonzero two-form has trivial kernel. This proves the first lower bound.

For the second bound we use Rechtman's argument for minimal geodesible flows \cite[closing remark, preprint pp.~21--22]{Re}. Indeed, $X/\alpha(X)$ pairs to one with $\alpha$ and annihilates $\dd\alpha$. Suppose every orbit is dense and $\dim Q=3$. By \eqref{kernel}, the zero set of $\dd\alpha$ is closed and invariant. If nonempty it is all of $Q$. Otherwise at each point take $Y,Z$ with $\dd\alpha(Y,Z)\ne0$. Then
\[
 (\alpha\wedge\dd\alpha)(X,Y,Z)=\alpha(X)\dd\alpha(Y,Z)\ne0.
\]
Thus $\alpha\wedge\dd\alpha$ orients $Q$, $\alpha$ is a contact form and $X/\alpha(X)$ is its Reeb field. Taubes's theorem \cite{T} supplies a periodic orbit. The positive time change preserves orbit sets, and a periodic orbit of a nonsingular smooth flow is a compact embedded circle, hence a proper closed subset of a three-manifold. This contradicts density. The argument uses only positivity of $\alpha(X)$ after \eqref{kernel}.
\end{proof}

\section{A compact manifold and its two flows}\label{flows}
Let $S$ be a closed oriented hyperbolic surface of genus at least two. Write
\[
 M=T^1S=\Gamma\backslash\PSL(2,\R)
\]
for the quotient by its torsion-free cocompact uniformizing lattice. The three-dimensional \emph{configuration space} is $M$ itself. Left-invariant fields descend because the lattice acts on the left. Take the traceless matrices
\[
 A=\tfrac12\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 U=\begin{pmatrix}0&1\\0&0\end{pmatrix},\quad
 V=\begin{pmatrix}0&0\\1&0\end{pmatrix}.
\]
Denote the descended fields by the same letters and the dual coframe by $a,u,v$. Matrix multiplication and the formula $\dd a(Y,Z)=-a([Y,Z])$ for invariant fields give
\begin{equation}\label{br}
\begin{aligned}
 {}[A,U]&=U,&[A,V]&=-V,&[U,V]&=2A,\\
 \dd a&=-2u\wedge v,&\dd u&=-a\wedge u,&\dd v&=a\wedge v.
\end{aligned}
\end{equation}
Right multiplication by $\exp(sA)$ and $\exp(sU)$ induces the geodesic and horocycle flows of $S$. We use two classical facts \cite[Theorems 7.1, 7.3, 9.8 and the example after Corollary 7.5]{Mc}. Each time-one map is mixing for normalized Liouville measure, which has full support. Every orbit of the continuous horocycle flow is dense by Hedlund's theorem.

The mixing conclusion holds for every nonzero time. For either time-one map $f$ and nonempty open sets $O,W$, mixing gives $O\cap f^{-n}W\ne\varnothing$ for every sufficiently large $n$. For each member $W$ of a countable basis of nonempty opens, $\bigcup_{n\ge0} f^{-n}W$ is open dense. Baire's theorem gives a point with dense forward orbit. We next explain why just one such point suffices for our four-dimensional construction.

\begin{lemma}\label{prod}
Let $h_s$ be a continuous flow on a compact metric space $M$. If all its orbits are dense and $h_1$ has a dense orbit, then
\[
 (y,t)\longmapsto (h_s y,t+s)\quad\text{on }M\times\R/\Z
\]
has all orbits dense.
\end{lemma}
\begin{proof}
An orbit closure $K$ projects onto $M$ since its projection is compact and dense. Take $x$ with dense integer orbit and choose $(x,c)\in K$. At integer times the clock returns to $c$. Hence $K$ contains $M\times\{c\}$. Translating this slice gives every slice.
\end{proof}
Here orbits may be taken two-sided. On a compact space the forward limit set is nonempty, closed and invariant under all times, so minimality gives dense forward tails as well.

\section{Positive kinetic energy and the action around a rectangle}
\begin{proof}[Upper bounds in Theorem~\ref{main}]
We write $\beta^2$ for $\beta\otimes\beta$. On $M$ choose
\begin{equation}\label{g3}
 g_3=a^2+\tfrac52(u^2+v^2),\qquad X=A,\qquad\alpha=a .
\end{equation}
Then $g_3(X,\cdot)=\alpha$, $\alpha(X)=1$ and $\ii_X\dd\alpha=0$. Equation~\eqref{graph} gives an invariant graph, and the diagonal flow gives a dense orbit. Yet $\dd a(U,V)=-2$ everywhere.

On $M\times\R/\Z$ write $T=\partial_t$ and $\dd t$ for the global clock form. For any real $e\ne0$ set
\begin{equation}\label{g4}
 X=U+T,\qquad\alpha_e=\dd t+e v,\qquad
 g_{4,e}=\alpha_e^2+a^2+v^2+(u-\dd t)^2 .
\end{equation}
The four squared forms are a coframe, so the metric is positive definite. Only the first evaluates nontrivially on $X$, taking value one. Thus $g_{4,e}(X,\cdot)=\alpha_e$, and $\dd\alpha_e=e\,a\wedge v$ is nonzero with $X$ in its kernel. Again \eqref{graph} applies. Lemma~\ref{prod} gives density for every orbit. The frames, quotient charts and metrics in both constructions are analytic.
\end{proof}

The action discrepancy can be read off without integrating along a long orbit. At fixed clock time use the rectangle
\[
 (s,r)\longmapsto \Gamma g\exp(rV)\exp(sA),\quad
 0\le s\le b,\quad 0\le r\le c .
\]
Its invariant tangent components are $A$ and $\operatorname{Ad}_{\exp(-sA)}V=\exp(s)V$. Its pullback of $\alpha_e$ is $e\exp(s)\,\dd r$. With the boundary orientation from $\dd s\wedge\dd r$ the action is
\begin{equation}\label{action}
 \oint\alpha_e=e c(\exp b-1).
\end{equation}
For small $b,c>0$ the rectangle lies in a chart. Varying $c$ continuously gives distinct actions even modulo any prescribed positive quantum if the variation is small enough. In contrast, every trajectory segment has action equal to elapsed time for \emph{all} $e$. Measurements along the orbit alone do not enforce the loop rule.

\subsection*{The momentum equation in a moving frame}
Write $P_Y(q,p)=p(Y_q)$. In the descended frame put $(r,m,n)=(P_A,P_U,P_V)$, appending $k=P_T$ in dimension four. Here $n$ denotes a momentum component only. For $\{F,G\}=F_qG_p-F_pG_q$ with summation understood,
\begin{equation}\label{euler}
 \{P_Y,P_Z\}=-P_{[Y,Z]},\qquad
 \dot P_Y=p([x,Y]),\qquad x=\sum_i H_{P_i}E_i .
\end{equation}
The first identity follows by differentiating $p_jY^j(q)$. In the second, $H$ is a function of frame momenta alone, $Y$ is a frame field and the bracket treats the components of $x$ as constants. The base velocity is $x$. These equations still apply to the frame components on $M$ if $H$ also depends on an independent canonical coordinate and its momentum.

\section{A positive definite counterexample to both implications}\label{sec:positive}
Take $B=(U+V)/2$ and $K=(U-V)/2$. The brackets and the period of the rotation group in $\PSL(2,\R)$ are
\[
 [A,B]=K,\qquad [K,A]=-B,\qquad [K,B]=A,\qquad \exp(2\pi K)=1.
\]
Let $\theta$ be colatitude and $\psi$ longitude on a unit sphere. Form the quotient
\[
 Q=(M\times S^2)/S^1,\qquad
 (g,\theta,\psi)\cdot s=(g\exp(sK),\theta,\psi+s).
\]
The rotation on $M$ is free since it rotates a unit tangent vector. The diagonal action is free even at the poles. This is a closed analytic four-manifold, a sphere bundle over $S$. Off the poles use the representative with $\psi=0$. In $M\times(0,\pi)$ write $r,b,j$ for the momenta on $A,B,K$, and $p$ for the momentum on $\partial_\theta$. Put $x=\cot\theta$.

\subsection*{The kinetic energy and four constants}
Consider the Hamiltonian and four proposed first integrals
\begin{align}
 H&=\tfrac12\bigl(r^2+b^2+(1+2x^2)j^2+2p^2\bigr),\label{newH}\\
 j,\qquad I&=p^2+j^2x^2,\qquad F+iG=(r+ib)(p+ijx).\label{four}
\end{align}
The eigenvalues of the fibre Hessian in this coframe are $1,1,1+2x^2,2$. The mechanism is that the two complex factors rotate at equal and opposite speeds. Their product retains the relative information needed to solve for both transverse momenta.

To check smoothness at the poles, identify cotangent vectors downstairs with covectors upstairs annihilating the generating vector of the action, modulo the circle. Denote the upstairs momentum components on $M$ by $\tilde r,\tilde b,\tilde j$ and write $L=(L_1,L_2,L_3)$ for the ordinary angular momentum on $S^2$, using the round metric to identify vectors and covectors. The constraint is $\tilde j+L_3=0$. The global formulas are
\begin{align*}
 H&=\tfrac12(\tilde r^2+\tilde b^2-\tilde j^2)+|L|^2
   =\tfrac12(\tilde r^2+\tilde b^2+\tilde j^2)+L_1^2+L_2^2,\\
 j&=\tilde j,\qquad I=L_1^2+L_2^2,\qquad
 F+iG=(\tilde r+i\tilde b)(L_2+iL_1).
\end{align*}
Under the diagonal action the factors acquire multipliers $e^{is}$ and $e^{-is}$, respectively, by the brackets above and rotation about the third axis. At $\psi=0$ we have $L_1=-L_3\cot\theta$, $L_2=p$. This recovers \eqref{newH}--\eqref{four}. If $H=0$, every component in the second sum of squares vanishes, including $\tilde j$, hence $L_3=0$ as well. Since the sphere covector is tangent, zero angular momentum implies it vanishes. Thus the descended form is strictly positive on all nonzero covectors. Its inverse defines the claimed Riemannian metric.

Hamilton's equations on the chart, using \eqref{euler} on the $M$ factor, are
\begin{equation}\label{ode}
\begin{aligned}
 g^{-1}\dot g&=rA+bB+(1+2x^2)jK,& \dot j&=0,\\
 \dot r&=-\omega b,& \dot b&=\omega r,\\
 \dot\theta&=2p,& \dot p&=\omega jx,
 \qquad \omega=2j(1+x^2).
\end{aligned}
\end{equation}
Here $g^{-1}\dot g$ denotes the velocity in the descended frame. Since $\dot x=-2p(1+x^2)$, the complex derivatives are $i\omega(r+ib)$ and $-i\omega(p+ijx)$. Thus \eqref{four} are conserved. Their brackets with $H$ vanish globally by continuity.

\subsection*{A compact regular level with two branches}
Take the full common level
\[
 \Lambda=\{j=1,\ I=1,\ F=1,\ G=0\}.
\]
It misses the poles since $L_3$ vanishes there. The second factor in \eqref{four} has unit modulus, so the equations are equivalent to
\begin{equation}\label{level}
 j=1,\qquad p^2+x^2=1,\qquad r=p,\qquad b=-x.
\end{equation}
In particular $H=2$ and $\Lambda$ is diffeomorphic to $M\times S^1$. The projection covers precisely the band $\pi/4\le\theta\le3\pi/4$. In its interior $p=\pm\sqrt{1-x^2}$. The determinant of the derivative of $(j,I,F,G)$ with respect to $(j,p,r,b)$ is $2pI$. At either endpoint replace the $p$ column by the $x$ column, giving $2j^2 xI\ne0$. Since $x=\pm\sqrt{1-p^2}$ near the endpoints, these are ordinary folds of the projection. The common level is smooth there. Indeed $\dot p=4x$ there. The two sheets join and the flow passes through.

If energy itself is required in the list, the identity
\[
 2IH=F^2+G^2+j^2 I+2I^2
\]
gives $\partial H/\partial I=1/2$ at this level with $j,F,G$ fixed. Thus $(j,H,F,G)$ works locally. Globally the energy substitution also admits $I=1/2$. We use \eqref{four} to distinguish the levels. In particular, $\{j,G\}=-F=-1$ on $\Lambda$, so conservation does not imply mutual involution.

\subsection*{Every orbit is dense}
On $\Lambda$ write $p-ix=e^{i\phi}$. Then $\dot\phi=\omega$ and the rotation $k=\exp(\phi K)$ is single-valued. Put $N=A-K$. The identity
\[
 \operatorname{Ad}_{k^{-1}}N=pA-xB-K
\]
shows from \eqref{ode} that $g=h k$ with $h^{-1}\dot h=N$. The nonzero matrix $N$ satisfies $N^2=0$. Its right flow is a horocycle flow up to conjugacy and a nonzero time scaling. For example $N=\tfrac12\left(\begin{smallmatrix}1&-1\\1&-1\end{smallmatrix}\right)$ has image equal to its kernel, so a basis starting with a kernel vector puts it into the required triangular form.

The rotation speed $\dot\phi$ varies. For a uniform clock put
\[
 u=\sqrt2\cos\theta,\qquad v=p\sin\theta.
\]
Now $u^2+v^2=1$, $\dot u=-2\sqrt2\,v$ and $\dot v=2\sqrt2\,u$. The inverse has $\cos\theta=u/\sqrt2$ and $p=v/\sin\theta$, with $\sin\theta>0$ on the band. Consequently the flow on $\Lambda$ is smoothly conjugate to the product of the $N$ flow and a circle of period $\pi/\sqrt2$. Rescaling time in Lemma~\ref{prod} proves minimality. In particular one forward trajectory recovers \emph{both} momentum values at every interior configuration as limits. The branches are not assigned using different initial motions.

\subsection*{The failure is local on each sheet}
Let $\alpha_\pm$ denote the one-forms given by \eqref{level} on the open band. On a fixed latitude their coefficients in the invariant frame are constant. Hence
\begin{equation}\label{minusone}
 \boxed{\displaystyle\dd\alpha_\pm(A,B)=-\alpha_\pm([A,B])=-j=-1.}
\end{equation}
This obstruction survives on the two-sheeted level $\Lambda$, since the projection is locally a diffeomorphism away from the folds. On a sufficiently small oriented disk tangent to $A,B$ at its center, Stokes's theorem gives nonzero boundary action tending to zero with the disk area. Even reducing action modulo a fixed positive quantum cannot remove the discrepancy. This proves Theorem~\ref{positive}.

\smallskip\noindent\textbf{Dependence on the chosen constants.}
The dense-orbit phenomenon is not confined to the parabolic case. For $j\ne0$, $I>0$ and $F^2+G^2>Ij^2$, put $R=\sqrt{(F^2+G^2)/I}$. On this level
\[
 e^{i\phi}=\frac{r+ib}{R}=\frac{F+iG}{R(p+ijx)} .
\]
Since $|p+ijx|^2=I>0$, this circle-valued phase is a single-valued function of $(\theta,p)$, even when $G\ne0$. The same rotation therefore leaves the generator $RA-jK$, now hyperbolic. The clock $(\sqrt{I+j^2}\cos\theta,p\sin\theta)$ has radius $\sqrt I$ and frequency $2\sqrt{I+j^2}$. Its return map on the first factor is mixing, so it has a dense orbit. Its suspension gives a dense trajectory in the common level, and the curl in \eqref{minusone} becomes $-j$. We assert minimality only for the parabolic example above.

\section{One global momentum with positive kinetic energy}\label{single}
The folds in Theorem~\ref{positive} raise a sharper question. Can one orbit and algebraic constants determine a single smooth momentum at every configuration? There are two meanings of determination here. Unique real solvability is weaker than invertibility of the momentum derivative. The difference matters even on a graph without a single singular point.

\begin{theorem}\label{sheet}
On $M\times\R/\Z$ there is a positive definite analytic geodesic Hamiltonian with three generically independent polynomial integrals whose joint real level is one global analytic graph. Every orbit on it is dense and its momentum form is nowhere closed. The maximum rank of local $C^1$ first integrals defined near the entire graph is two along it. Among global smooth first integrals algebraic in momentum the maximum rank anywhere is three.
\end{theorem}

\begin{proof}
Let $(r,m,n,k)$ be dual to $(A,U,V,T)$. Put
\begin{equation}\label{energyS}
 C=r^2+mn,\qquad D=r^2+m^2+(n-k)^2,\qquad H=C+D+k^2 .
\end{equation}
This is a Riemannian kinetic energy since
\[
 H=2r^2+(m+n/2)^2+2(k-n/2)^2+n^2/4.
\]
The velocity has components $(4r,n+2m,m+2(n-k),4k-2n)$. By \eqref{euler} the momentum equations are
\begin{equation}\label{bodyS}
 \dot r=2(n(n-k)-m^2),\quad \dot m=2rm-4r(n-k),\quad
 \dot n=4rm-2rn,\quad \dot k=0.
\end{equation}
Substitution gives $\dot C=0$. The $k,m,n$ minor of $(k,C,H)$ equals $2(n(n-k)-m^2)$, a nonzero polynomial. The real solution is unique. We have
\[
 \boxed{\quad k=1,\quad C=0,\quad H=1\quad\Longleftrightarrow\quad
        (r,m,n,k)=(0,0,1,1)=:p_* .\quad}
\]
Indeed $D=0$ forces three real squares to vanish. The graph has momentum form $\alpha=v+\dd t$ with $\dd\alpha(A,V)=1$. The base velocity is $U+2T$. Lemma~\ref{prod} with clock period $1/2$ gives density of every orbit. Thus a single trajectory recovers the same unique solution everywhere. On this graph $\dd H=\dd C+2\dd k$ and $\dd C=\dd m$.

To exclude additional independent differentials there, linearize \eqref{bodyS} at $p_*$. In variations $(R,L,N,K)$ the linear equation is
\[
 (\dot R,\dot L,\dot N,\dot K)=(2(N-K),0,-2R,0).
\]
Its time-$\pi$ map is the identity. The restriction of a $C^1$ first integral to the graph is constant by density. Its differential consequently has only a momentum part $\ell_q$. Differentiating conservation at time $\pi$ gives $\ell_{q'}=\ell_q$ for the time-$\pi$ image $q'$ of $q$. This sampled motion has a dense orbit. In fact its first factor is mixing and its second is rotation by $2\pi$ modulo one. Between two nonempty open rectangles all sufficiently large iterates work in the first factor and arbitrarily large ones work in the second. The Baire argument in \S\ref{flows} applies. Hence $\ell_q$ is constant. Conservation for all times makes this covector annihilate the image of the linearized generator, the $R,N$ plane. The independent differentials $\dd k,\dd C$ attain the remaining two dimensions. The last assertion follows from Theorem~\ref{obstruction} below and the nonzero minor above.
\end{proof}

\noindent\textbf{The final paragraph on p.~92.}
After his equation (14) Einstein also says that with fewer than $l$ such integrals the momenta cannot be expressed through the coordinates. Counting functionally independent global smooth algebraic integrals, this fails on a specified real level. The example even has a single polynomial first integral $(k-1)^2+D$ whose zero set is that graph. This observation is about real equations. The zero set of a sum of squares behaves differently over the complex numbers. It does not contradict the dimension count at a regular value or establish generic solvability. If the last paragraph concerns only regular elimination, the objection to it disappears. We do not count a redundant fourth equation as an independent integral.

\section{Why a fourth integral cannot repair this family}\label{rigid}
Use the frame $(A,B,K,T)$ of \S\ref{sec:positive} with the circle adjoined. Throughout this section algebraic means satisfying a nonzero polynomial relation on each entire real momentum fibre. The coefficients may depend on the base point. We require the integral itself to be smooth everywhere.

\begin{theorem}\label{obstruction}
For every positive definite quadratic kinetic energy with constant coefficients in this frame on $M\times\R/\Z$, every global smooth first integral algebraic in the momenta is independent of the base in the frame coordinates. The same holds for integrals real analytic in momentum and smooth jointly. Any family of these integrals has differential rank at most three everywhere, without an involution hypothesis.
\end{theorem}

\begin{proof}
\emph{A stationary momentum.}
A constant change of the first three axes preserving the brackets puts the Hamiltonian in the form
\[
 2H=a r^2+b y^2+c j^2+2k(er+fy+gj)+d k^2,
 \qquad a\ge b>0,\quad c>0.
\]
Indeed, in the positive definite three-dimensional block diagonalize the self-adjoint operator representing the Lorentz form $r^2+y^2-j^2$. Normalize the eigenvectors for that form and choose signs for orientation and time orientation. This gives a proper Lorentz change of frame, preserving the brackets since they are determined by the Lorentz form and the volume form. When $a=b$, rotate the positive plane to make $f=0$. Positivity gives $g^2<cd$.

Write $(u,v_0,w,\nu)=H_p$ in these coordinates. The momentum vector field is
\[
 E(p)=(-v_0j-wy,\ uj+wr,\ uy-v_0r,\ 0).
\]
We seek $p_0$ with $ek=0$, $(a-b)y=fk$, $(a+c)j=-gk$. Then $(u,v_0,w)=a(r,y,-j)$ and $E(p_0)=0$. If $e\ne0$, take $(1,0,0,0)$. Otherwise take $k=1$, $j=-g/(a+c)$ and $y=f/(a-b)$ when $a>b$, or $y=0$ when $a=b$. Choose $r$ so large that $r^2+y^2>j^2$. In the latter construction $\nu=d+fy-g^2/(a+c)>0$, and in the former $\nu=e\ne0$.

The group generator is hyperbolic since its square is a strictly positive scalar matrix. Its right flow is conjugate to a nonzero rescaling of the geodesic flow. Choose a time $s>0$ with $s\nu$ irrational. The resulting base map $T_0$ has a dense orbit by the open-rectangle argument above. Meanwhile, in the order $k,y,j,r$, $DE(p_0)$ is block lower triangular with outer diagonal entries zero and middle block
\[
 \begin{pmatrix}0&r(a+c)\\r(a-b)&0\end{pmatrix}.
\]
Its spectrum is real, including the repeated-axis case. Thus the time-$s$ momentum derivative $L=\exp(sDE(p_0))$ is triangularizable over $\R$ with positive diagonal.

\emph{All momentum derivatives.}
Write the time map as $(q,p)\mapsto(\mathcal B(q,p),P(p))$. The second component is autonomous by \eqref{euler}. For a first integral $F$ let $J_i(q)$ be its degree-$i$ homogeneous Taylor term in momentum at $p_0$. We prove that each is independent of $q$. The constant term follows by density. If all lower terms are independent of the base, subtract conservation at $(q,p_0+\epsilon z)$ and $(q',p_0+\epsilon z)$. The lower terms cancel exactly on both sides, since the two final momenta agree. Dividing by $\epsilon^i$ and passing to the limit gives
\[
 [J_i(T_0q)-J_i(T_0q')](Lz)=[J_i(q)-J_i(q')](z).
\]
Taylor remainders are uniform locally in the base by smoothness. Substitution by $L$ acts triangularly on homogeneous polynomials in an ordered monomial basis with positive diagonal entries. In triangular order, after earlier coefficients are constant, each coefficient $h$ therefore satisfies
\[
 \lambda(h(T_0q)-h(T_0q'))=h(q)-h(q'),\qquad \lambda>0.
\]
Taking the maximum over pairs and using surjectivity gives $\lambda\operatorname{osc}h=\operatorname{osc}h$. If $\lambda=1$, then $h\circ T_0-h$ is constant, hence zero by boundedness. Density completes the induction.

\emph{From derivatives to the entire fibre.}
For analytic functions the identity theorem suffices. For the algebraic case restrict the difference of the values at two bases to $p_0+t z$. For a dense set of directions both polynomial relations specialize to nonzero polynomials, since identically vanishing on a line imposes polynomial conditions on $z$. The difference $w(t)$ satisfies a nonzero polynomial relation too, by eliminating the two values (or taking the product over all pairs of roots). Clearing denominators extends the identity across finitely many exceptional parameters by continuity. This smooth function is flat at zero. Divide the relation by the highest common power of its value variable. Wherever $w\ne0$ it gives
\[
 A(t)=-w(t)B(t,w(t)),\qquad A\not\equiv0
\]
with polynomial $A,B$. No sequence of such points can approach a flat zero, as $A$ has finite order there and $B$ is locally bounded. Thus $w$ vanishes on a neighborhood of zero and then on the entire line, since any finite endpoint of a zero interval is again flat. Continuity in direction finishes the argument.

Finally all these differentials annihilate the same body vector $E(p)$. Its second component at $(1,0,1,0)$ equals $a+c>0$. Off the zero set of this nonzero polynomial vector field the rank is at most three. All four-row minors vanish everywhere by continuity.
\end{proof}

This rules out regular elimination by four globally smooth first integrals algebraic or analytic in momentum throughout this family, even with arbitrary couplings to the clock. Theorem~\ref{positive} uses a variable coefficient and a different bundle. The general question with one smooth graph and full rank remains open here.

\section{A single global sheet for indefinite metrics}
\begin{proof}[Proof of Theorem~\ref{joint}]
Take $H_0=(r^2+mn)/2$ and $\widehat H_0=H_0+k^2/2$. Both have nonsingular fibre Hessians. In dimension four the velocity is $rA+(n/2)U+(m/2)V+kT$. Omit $kT$ in dimension three. Substitution in \eqref{euler} gives zero for every momentum derivative along the flow. Thus the frame momenta are first integrals and give linear coordinates on every fibre. Three levels suffice.
\[
\begin{array}{c|c|c|c|c}
\text{momentum values}&\alpha&x&\alpha(x)&\dd\alpha\\ \hline
(1,0,0)&a&A&1&-2u\wedge v\\
(0,0,2)&2v&U&0&2a\wedge v\\
(0,0,2,1)&\dd t+2v&U+T&1&2a\wedge v
\end{array}
\]
These are right translations. The first has a dense orbit and the other two are minimal by Hedlund's theorem and Lemma~\ref{prod}. To include energy among the integrals, replace $r,m,k$, respectively, by the Hamiltonian. Its corresponding partial derivative is nonzero, so this preserves local solvability.
\end{proof}

In the null row the nonzero velocity pairs to zero with the momentum, so Reeb normalization fails. In dimension two \eqref{kernel} still forces closedness along a dense nonstationary orbit, hence everywhere, even for indefinite metrics.

\section{The same graph motion with different ranks}
\begin{theorem}\label{rank}
For the graphs of $a$ in \eqref{g3} and $\dd t+v$ in \eqref{g4}, the maximum rank of $C^1$ first integrals defined on a neighborhood of the whole graph is respectively one and two at every graph point. Each graph also admits a regular indefinite quadratic Hamiltonian with the same parametrized graph motion and full integral rank, respectively three and four.
\end{theorem}
\begin{proof}
For the indefinite realizations use $H_0$ in dimension three and $2H_0+k^2/2$ in dimension four. The rescaling doubles the $U$ velocity at $n=1$ from $1/2$ to $1$. All frame momenta remain constant.

For the positive realizations the inverse metrics send $(r,m,n)$ and $(r,m,n,k)$ to the following velocities in the corresponding frames:
\[
 x_3=(r,2m/5,2n/5),\qquad
 x_4=(r,2k+3m-n,n-k-m,2k+2m-n).
\]
This follows by pairing with the coframes in \eqref{g3} and \eqref{g4}. The momentum equation \eqref{euler} is autonomous in these variables. For $x=(x_A,x_U,x_V,x_T)$ it reads
\[
 \dot r=-m x_U+n x_V,\quad
 \dot m=m x_A-2r x_V,\quad
 \dot n=2r x_U-n x_A,\quad \dot k=0 .
\]
Linearizing the first three equations at $(1,0,0)$ with $x_3$, and all four at $(0,0,1,1)$ with $x_4$, gives
\[
 \begin{aligned}
 D_3(R,M,N)&=(0,M-4N/5,4M/5-N),\\
 D_4(R,M,N,K)&=(N-2M-K,0,R,0).
 \end{aligned}
\]
For $D_3$ the vectors $(0,2,1)$ and $(0,1,2)$ have eigenvalues $3/5$ and $-3/5$, respectively. For $D_4$ the vectors $(1,0,1,0)$ and $(1,0,-1,0)$ have eigenvalues $1$ and $-1$.

Let $F$ be any such integral. Its restriction to the graph is constant by density. In frame coordinates its differential there therefore has only a momentum part $\ell_y$ at base point $y$, uniformly bounded by compactness. Vary the initial momentum by an eigenvector $w$ of eigenvalue $\lambda\ne0$. Differentiating conservation along the graph gives
\[
 \ell_y(w)=\exp(\lambda s)\,\ell_{\phi_s y}(w).
\]
The initial variation may also move the terminal base point, but that differential vanishes. For each fixed finite time the variation stays in the domain for sufficiently small initial displacement, by continuous dependence along the compact orbit segment. Send $s$ to the end of the real line where the exponential decays. Thus $\ell_y$ kills both eigenvectors. The rank is at most the dimension minus two. Energy attains one, and in dimension four $H_{g_{4,1}}$ and $k$ attain two since their fibre derivatives are $U+T$ and $T$ on the graph.
\end{proof}

The neighborhood must contain the entire graph. A single flow box gives no such bound.

\section{Scope and prior work}
Einstein's condition (11) concerns actions on closed curves, which need not be trajectories. His argument on pp.~90--91 for invariance under deformation uses condition (10). We accept that argument on smooth closed branches. The error lies in declaring the condition automatic. Formula~\eqref{action} exhibits its failure within a chart, so passage to a covering space cannot repair it. No conclusion about the validity of a quantization rule on a Lagrangian torus follows from these examples.

For the history and reception of the rule, Navarro \cite[p.~13, n.~21]{Na} points to Bergia and Navarro \cite{BN}. Stone \cite{St} explains the difficulty posed by chaotic motion. Here the local obstruction occurs even for a periodic oscillator. The cumulative index to the \emph{Collected Papers} \cite{Ix} lists invariant tori and classical chaos at vol.~6, p.~567, in the notes to document~45. We make no claim to have been first to notice a gap in the argument.

Epstein's contemporary discussion \cite[pp.~127--129]{Ep} concerns the selection of circuits and real branches. Afriat \cite[\S\S4--5]{Af} explicitly questions the passage from a single motion to a potential and discusses Poisson compatibility. He also offers a weaker reading of the second assertion in terms of finitely many momenta. Theorem~\ref{positive} has at most two values per fibre, and the smooth graphs have just one. On that reading existence of a field survives, but the differential condition used for the action does not follow. We do not attribute a formal modern theorem about arbitrary manifolds to Einstein.

\newpage
Cari\~nena et al.\ \cite[\S7.1]{CG} already distinguish invariant sections from closed ones and derive the trace-form example on Lie groups. We descend it to a compact quotient with dense motion. The positive construction couples a quadratic invariant to spherical angular momentum through a circle action. In Arnaud's flat three-torus example \cite[Proposition 1]{Ar} a position coordinate is conserved. Our examples have nonabelian fundamental group and leave Herman's torus question open. Asselle \cite{As} considers graphs over the hyperbolic plane. Here we use the unit tangent bundle of a closed surface.

Bolsinov, Veselov and Ye \cite[Theorem 5.2]{BV} bound the rank on the positive-discriminant region of a naturally reductive three-dimensional family. Theorem~\ref{obstruction} allows any positive block, a circle and all mixed terms. It requires global regularity and fibre algebraicity or analyticity. Integrals defined only on an open region lie outside its scope. The lower bounds in Theorem~\ref{main} are standard consequences. The examples show both are attained.

\section{Verification}
\IfFileExists{\proofzip}{The ZIP embedded in this PDF includes the source and a verification guide.}{This source-only build has no embedded archive.} Lean 4.28.0 with Mathlib checks 125 declarations. The axiom reports list only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\smallskip\noindent\textbf{Oscillator and phase.}
In \texttt{Oscillator.lean}, five proofs establish conservation along solutions, existence and uniqueness of the branch with $p,s>0$ on the stated box, and the first-derivative contradiction in \S\ref{sec:osc}. Three further proofs reconstruct the phase, test hyperbolicity and verify the clock identities for general levels in \S\ref{sec:positive}.

\smallskip\noindent\textbf{Geometric and rank results.}
The 117 results in \texttt{Einstein.lean} include the matrix test for involution, the Baire argument and the product argument of Lemma~\ref{prod}.

\smallskip
{\small\noindent\begin{tabular}{@{}p{.17\linewidth}@{\hspace{.025\linewidth}}p{.805\linewidth}@{}}
\hline
\strut Result & What Lean checks and what the proof assumes\\[2pt]\hline
\strut Theorem~\ref{positive} & Conservation for the reduced equations, the two branches, the fold tests and the local obstruction in a chart with the stated frame relations. Density uses the stated dynamical hypotheses.\\[3pt]
Theorems \ref{main}--\ref{joint} & The low-dimensional tests, the contact calculation and the frame identities. The three-dimensional reduction assumes the periodic-orbit implication for the Reeb field.\\[3pt]
Theorems \ref{sheet}--\ref{obstruction} & Real solvability, stationary momenta, linearizations and coefficient arguments. The general triangular argument takes the recurrence for coefficients as input.\\[3pt]
Theorem~\ref{rank} & The inverse metrics, linearizations, eigenpairs and annihilator constraints, and the \mbox{scalar} estimate used in the decay argument.\\[2pt]\hline
\end{tabular}\par}

\smallskip
The formalization is partial. The construction of the quotient manifolds, the identification of the cotangent flows, the global conjugacies and the external dynamical theorems remain written arguments. So do differentiation of the actual return maps, the full Taylor comparison and the algebraic elimination needed for continuation.

\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}}

\end{document}